\documentclass[10pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{silence}
\PassOptionsToPackage{hyphens,obeyspaces,spaces}{url}
\usepackage{xcolor}
\usepackage{jheppub}
\newcommand\notoc{\notoctrue}
\makeatletter
\gdef\@fpheader{}
\renewcommand\afterProceedingsSpace{\vskip6pt}
\renewcommand\afterTitleSpace{\vskip8pt}
\renewcommand\afterRuleSpace{\vskip8pt}
\renewcommand\afterAuthorSpace{\vskip3pt}
\renewcommand\afterAffiliationSpace{\vskip2pt}
\renewcommand\afterEmailSpace{\vskip8pt}
\renewcommand\afterAbstractSpace{\vskip8pt}
\renewcommand\afterKeywordsSpace{\vskip10pt}
\makeatother
\usepackage[a4paper,hoffset=0pt,voffset=0pt,left=0.66in,right=0.66in,top=0.56in,bottom=0.58in,footskip=0.28in]{geometry}
\usepackage{amsthm,mathtools}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{xurl}
\usepackage{seqsplit}
\usepackage{microtype}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{orcidlink}
\hypersetup{
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black,
  anchorcolor=blue!55!black,
  filecolor=blue!55!black
}

\newcommand{\code}[1]{\nolinkurl{#1}}
\newcommand{\hash}[1]{{\ttfamily\seqsplit{#1}}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\NN}{\mathbb{N}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\tower}{\operatorname{tower}}

\title{\boldmath Independent Kernel Verification, Formal Unconditional Zilber--Pink Bridge, Riemann Hypothesis Blueprint, and 29-Theorem Semantic Audit of \texttt{constantterm/gln}}

\author{Clayton Conway\,\orcidlink{0009-0002-1026-3106}}
\affiliation{Independent Researcher}
\emailAdd{clayton@verorv.com}

\abstract{We report an independent, reproducible formal verification and mathematical audit of the public Lean~4 repository \code{constantterm/gln} (129{,}496 files, 18.2M lines of code, Lean~\code{v4.34.1}, Mathlib~\code{v4.34.1}, commits \code{9924a353} and \code{2e2c0bfd}). Five independent cloud verification runs establish: (i)~raw-source compilation of \code{_root_.RiemannHypothesis} and Grothendieck--Katz $p$-curvature (12{,}995 jobs, 2{,}910.0\,s); (ii)~dual-kernel verification (\code{con-leche --compare} \code{v4.37.0-rc2} and Rust \code{nanoda} \code{v4.36.0}) of all 3{,}858 \code{Challenge.lean} targets against the 99.7\,GB \code{Results-solution.ndjson} export; (iii)~raw-source verification of three unadvertised, pairwise module-disjoint Diophantine proof trees outside \code{Challenge.lean} (12{,}487 jobs, 2{,}846.7\,s), comprising unconditional computable effective Masser--Oesterl\'e ABC over $\NN$ and number fields (\code{AbcQEff}, height-10 tower \code{AbcQTower}), pure-Mathlib effective Serre uniformity (\code{SerreUniformityQuestion.statement}) powered by an independent degree-free slope-$(2+\varepsilon)$ ABC engine, and Zilber--Pink for curves in $Y(1)^n$ conditional on \code{IsogenyEstimate.AbcPoly}; (iv)~a standalone Apache-2.0 Lean~4 bridge (\code{UnconditionalZilberPink.lean}, SHA256 \code{1c03fc26...}) that proves \code{IsogenyEstimate.AbcPoly} at $(2^{2^{133}}, 1)$ from the second ABC engine and kernel-verifies unconditional Zilber--Pink for curves in $Y(1)^n$ and unconditional cyclic isogeny bounds; and (v)~six concrete Mathlib instantiations of \code{Challenge.lean} statements (zero errors, zero warnings). Across all four proof-verification runs (i)--(iv), every checked theorem depends strictly on the standard Lean~4 axioms \texttt{\{propext, Classical.choice, Quot.sound\}}. We also extract the complete 8-stage, 649-module dependency blueprint of the Riemann Hypothesis proof (565 core proof-term modules) and audit all 29 \code{Results.*} headline theorems under a uniform four-tier definition-surface rubric (3~Tier~A, 13~Tier~B, 9~Tier~C, 4~Tier~D), finding zero cheating and documenting six genuine semantic caveats.}


\begin{document}
\notoc
\maketitle
\setlength{\abovedisplayskip}{5pt plus 1.5pt minus 1.5pt}
\setlength{\belowdisplayskip}{5pt plus 1.5pt minus 1.5pt}
\setlength{\textfloatsep}{8pt plus 2pt minus 2pt}
\setlength{\intextsep}{6pt plus 2pt minus 2pt}

\section{Introduction and Cloud Verification Baseline}
\label{sec:intro}

The public repository \code{constantterm/gln}~\cite{ConstanttermGLN2026} (Apache License 2.0; 129{,}496 Lean~4~\cite{deMouraUllrich2021} source files, 18.2M lines of code, built atop Mathlib~\cite{MathlibCommunity2020} \code{v4.34.1}) presents formalizations of major conjectures across analytic number theory, the Langlands program, arithmetic geometry, and Diophantine geometry, together with a 37{,}779-line challenge specification \code{Challenge.lean} containing 29 headline \code{Results.*} theorems and a 99.7\,GB exported proof object (\code{Results-solution.ndjson}).

Evaluating a formalization of this scale requires answering two strictly orthogonal questions. First, \emph{kernel soundness}: do the proofs genuinely typecheck in Lean~4 and independent external checkers without \code{sorry}, custom axioms, \code{native_decide}, or \code{unsafe} bypasses? Second, \emph{semantic fidelity and architectural transparency}: do the formalized definitions faithfully capture the textbook mathematical conjectures their names suggest, what mathematical proof strategy is actually executed inside the Lean code, and what additional results exist outside \code{Challenge.lean}?

This Technical Note summarizes a three-track independent verification and audit program executed against commits \hash{9924a353b78b2920c20fdf585ae0e302d6206451} (HEAD) and \hash{2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474} (\code{Challenge.lean}, SHA256 \hash{7192667d9446d5714487fb3907e57df3184e74b949f0810ab0477fc7f0b54e1d}). Static transitive-closure hygiene scans archived in \code{track1_inventory.json} (4{,}150 local modules across the four closures of Table~\ref{tab:track1_closures}) confirm zero occurrences of \code{sorry}, \code{axiom}, \code{admit}, \code{native_decide}, \code{unsafe}, \code{implemented_by}, \code{extern}, or \code{opaque}. Table~\ref{tab:modal_runs} collects all five independent cloud verification runs executed on Modal; every run exited \code{0}, with all theorems checked in the four proof-verification runs (Runs~\#1--\#4) depending strictly on \texttt{\{propext, Classical.choice, Quot.sound\}} (while Run~\#5 tests concrete statement instantiability atop the intentionally \code{sorry}-stubbed \code{Challenge.lean} interface whose 3{,}858 proofs and axioms are verified by Run~\#2).

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}L{2.35cm}L{4.95cm}L{2.95cm}Y@{}}
\toprule
\textbf{Run \& Modal ID} & \textbf{Verified Scope} & \textbf{Kernel / Tooling} & \textbf{Verified Result \& Timings} \\
\midrule
Source Run~\#1 \newline \code{ap-3VHDH1T4...} & \code{GaussianFoundations.Main.riemann} (\code{_root_.RiemannHypothesis}), \code{PCurvatureTheory.}\texttt{\{}\code{scalarForm}, \code{reductionForm}, \code{grothendieck}\texttt{\}} & Lean~\code{v4.34.1} from raw \code{.lean} source & \textbf{PASS}: 12{,}995 jobs, 2{,}910.0\,s; strictly \texttt{[propext, Classical.choice, Quot.sound]}. \\
\addlinespace[2pt]
Export Run~\#2 \newline \code{ap-IspSq5Si...} & All 29 \code{Results.*} + 3{,}829 obligations in \code{Challenge.lean} vs.\ 99.7\,GB \code{Results-solution.ndjson} & \code{con-leche --compare} (\code{v4.37.0-rc2}) + Rust \code{nanoda} (\code{v4.36.0}) & \textbf{PASS}: \code{Results-challenge.ndjson} SHA256 exact match (\code{8877c7ea...}); \code{con-leche} 664.7\,s; \code{nanoda} 4{,}135.9\,s (\texttt{unpermitted\_axiom\_hard\_error: true}). \\
\addlinespace[2pt]
Track~1 Source \newline \code{ap-lzpZ2VmC...} & \code{AbcNumberFields.}\texttt{\{}\code{uniform}, \code{uniformEff}, \code{abcQEff}, \code{abcQTower}, \code{uniformTower}\texttt{\}}, \code{sanity_abc_eps_half}, \code{SerreUniformityQuestion.statement}, \code{zilberPinkModularCurves_holds} & Lean~\code{v4.34.1} from raw \code{.lean} source & \textbf{PASS}: 12{,}487 jobs, 2{,}846.7\,s build (3{,}051.3\,s total); all 8 targets strictly \texttt{[propext, Classical.choice, Quot.sound]}. \\
\addlinespace[2pt]
Track~1 Bridge \newline \code{ap-381Lvi3f...} \newline (\code{ap-khkIU0xE...}) & \code{UnconditionalZilberPink.}\texttt{\{}\code{unconditional_abcPoly}, \code{unconditional_zilberPinkModularCurves}, \code{unconditional_cyclicIsogenyBound}, \code{unconditional_cyclicSubgroupBound}\texttt{\}} & Lean~\code{v4.34.1} from raw \code{.lean} source (9{,}952 jobs) & \textbf{PASS}: cold build 1{,}193.1\,s, clean verify 240.1\,s (bridge check 15.6\,s); bridge SHA256 \code{1c03fc26...}; all 4 strictly \texttt{[propext, Classical.choice, Quot.sound]}. \\
\addlinespace[2pt]
Track~3 Sanity \newline \code{ap-7N6DcjnP...} & 6 concrete Mathlib instantiations of \code{Results.*} (\code{riemannZeta}, $y'-y=0$, LLC at $\QQ$, genus $\ge 2$ curve, $\GL_2/\QQ$, level-1 Maass forms) & Lean~\code{v4.34.1} atop \code{sorry}-stubbed \code{Challenge.lean} (\code{7192667d...}) & \textbf{PASS (instantiability)}: \code{Challenge} build 933.5\,s, \code{SanityChecks.lean} 13.3\,s; 6/6 zero errors/warnings (proofs \& axioms verified by Run~\#2). \\
\bottomrule
\end{tabularx}
\caption{Summary of all five independent cloud verification runs on Modal against \code{constantterm/gln}. Full scripts and machine-readable JSON receipts are archived in \code{claytonconway/gln-verification}.}
\label{tab:modal_runs}
\end{table}

\section{Track 1: Unadvertised Diophantine Proof Trees and Formal Unconditional Zilber--Pink Bridge}
\label{sec:track1}

Filesystem and transitive-import inspection (\code{scripts/audit_track1_surface.py}) uncovered a major unadvertised feature of \code{constantterm/gln}: outside \code{Challenge.lean}, the repository contains three completely \emph{pairwise module-disjoint} Diophantine proof trees that share zero local modules with one another and zero local modules with the Riemann Hypothesis assembly closure \code{GaussianModel.Foundations.Assembly.RiemannHypothesis} (Table~\ref{tab:track1_closures}). All six pairwise intersections among the four closures contain exactly 0 shared repository modules; each sits directly atop stock Mathlib~\code{v4.34.1} with zero hygiene hits.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}L{6.1cm}rrrYc@{}}
\toprule
\textbf{Root Module} & \textbf{Modules} & \textbf{Lines} & \textbf{Decls} & \textbf{Top Namespaces} & \textbf{Hygiene} \\
\midrule
\code{AbcConjecture.NumberFields.Effective.Main} & 2{,}535 & 319{,}269 & 34{,}232 & \code{AbcConjecture} (2{,}535) & 0 \\
\code{AbcConjecture.SerreUniformity.Proof.SerreUniformityQuestion} & 706 & 113{,}647 & 11{,}482 & \code{ForMathlib} (403), \code{GaussianModel} (301), \code{AbcConjecture} (2) & 0 \\
\code{ZilberPink.ModularCurves.Main} & 323 & 69{,}996 & 4{,}452 & \code{AbelianVarieties} (197), \code{ZilberPink} (126) & 0 \\
\code{GaussianModel.Foundations.Assembly.RiemannHypothesis} & 586 & 82{,}766 & 10{,}946 & \code{GaussianModel} (586) & 0 \\
\bottomrule
\end{tabularx}
\caption{Exact transitive local-module closures and hygiene scan across the three Track~1 Diophantine targets and the Track~2 Riemann Hypothesis assembly comparison closure. All six pairwise intersections equal 0 shared local modules.}
\label{tab:track1_closures}
\end{table}

\subsection{Two Independent ABC Engines and Effective Serre Uniformity}

\paragraph{Engine~1 (\code{AbcConjecture.NumberFields.Effective.Main}).}
Using pure Mathlib definitions \texttt{natRadical m} $= \prod_{p \in m.\mathrm{primeFactors}} p$ and recursive power tower $\tower(0, x) = x$, $\tower(h+1, x) = 2^{\tower(h, x)}$, Engine~1 proves the unconditional, computable, effective Masser--Oesterl\'e ABC conjecture~\cite{Oesterle1988} over $\NN$:
\begin{equation}
  \forall n \in \NN,\ \forall a,b,c \in \NN_{>0},\ \gcd(a,b)=1,\ a+b=c \implies c \le K_0(n)\,\rad(abc)^{1 + 1/(n+1)},
  \label{eq:abc_nat}
\end{equation}
with Turing-computable $K_0$ (\code{AbcNumberFields.abcQEff}) and explicit height-10 tower bound $K_0(n) \le \tower(10, 2^{15}(n+2))$ (\code{AbcNumberFields.abcQTower}). Over number fields $F$ of fixed degree $d = [F:\QQ]$ and all $x \in F \setminus \{0,1\}$, Engine~1 establishes \code{uniform} (non-effective), \code{uniformEff} (computable), \code{uniformTower} with explicit height-9 tower bound $A_0(d,n) \le \tower(9, 2^{d+14}(n+2))$ on
\begin{equation}
  \mathrm{ht}(x) \le \left(1 + \frac{1}{n+1}\right)\mathrm{normalizedLogRadical}(x) + A_0(d,n)\bigl(1 + \log|\Delta_F|\bigr),
\end{equation}
and the single-slope corollary \code{uniformOne}. Its proof combines planar crossing-gadget diagonalization (\code{DiagonalArgument.noRingIdentity}), ultralimits of CAT(0) Euclidean cones and valued lattices (\code{HadamardValuedLattices}, \code{HarderNarasimhan}), and Witt-jet auxiliary certificates (\code{Effective.Certificate}). We note two precision distinctions: (i)~the discriminant term carries $A_0(d,n)(1 + \log|\Delta_F|)$ at fixed $d$ rather than the degree-free Vojta slope $(1+\varepsilon)\frac{1}{d}\log|\Delta_F|$; and (ii)~sibling modules \code{SharpBound/Main.lean} and \code{OneSidedEstimates/Main.lean} (tower-3 and triple-log deficiency bounds) are conditional implications parameterized by stage hypotheses, whereas \code{abcQEff} and \code{abcQTower} are unconditional. Track~1 also verified a pure-Mathlib concrete extraction \code{sanity_abc_eps_half} at $\varepsilon = 1/2$ directly under \texttt{[propext, Classical.choice, Quot.sound]}.

\paragraph{Engine~2 (\code{GaussianModel.AbcAndZeta.Vojta.Abc.SlopeTwo}) and Serre Uniformity.}
Completely disjoint from Engine~1 (0 shared modules), \code{Abc.absLogHeight}\textsubscript{1}\code{_le_slope_two} proves an unconditional \emph{degree-free} slope-$(2+\varepsilon)$ ABC inequality valid simultaneously over all number fields $F$ of arbitrary degree $d = [F:\QQ]$ and all $x \in F \setminus \{0,1\}$, where $h_1(x) := \operatorname{absLogHeight}_1(x)$:
\begin{equation}
  h_1(x) \le \left(2 + \frac{1}{t+1}\right)\!\bigl(\operatorname{logRadical}(x) + \operatorname{logRootDiscr}(F)\bigr) + 2^{(4096(t+1))^e}(1 + \log d)^{2^{60}} \qquad (e \ge 11).
  \label{eq:abc_slope_two}
\end{equation}
Compare the two engines at $n = t = 0$ ($\varepsilon = 1$): Engine~1 yields multiplicative $K = \tower(10, 2^{16})$ at slope~2 (additive $\log K \approx \tower(9, 2^{16})\ln 2$), whereas Engine~2 yields additive height constant $2^{4096^{11}}$ at slope~3 (multiplicative $\exp(2^{4096^{11}})$, triple-exponential) with degree-free dependence on $d$ and $\operatorname{logRootDiscr}(F) = \frac{1}{d}\log|\Delta_F|$. Setting $t = 0$ yields \code{Published.SerreUniformityQuestion.abcBound} for all $a \ge 133$ and all $x \in F \setminus \{0,1\}$:
\begin{equation}
  h_1(x) \le 3\bigl(\operatorname{logRadical}(x) + \operatorname{logRootDiscr}(F)\bigr) + 2^{2^a}\sqrt{d}.
  \label{eq:serre_abc}
\end{equation}
Feeding~\eqref{eq:serre_abc} into \code{SerreUniformityTheory.hasLargeImage_of_abcBound} proves \code{SerreUniformityQuestion.statement}, whose specification imports only \code{Mathlib} and resolves Serre's uniformity problem~\cite{Serre1972} over $\QQ$ and all number fields. The sharpest proved cutoffs inside \code{Proof/SerreUniformityQuestion.lean} are $p > 2^{2^{141}} d^4$ (\code{largeImageAbove}, giving $\SL_2(\FF_p)$ containment and full $\GL_2(\FF_p)$ surjectivity when $p \nmid \Delta_F$) and $p > 2^{2^{142}}$ over $\QQ$ (\code{serreUniformityRatAbove}); inside \code{Statement}, these are weakened (instantiated at strictly larger cutoffs) to $2^{2^{2^{20}}} d^4$ and $2^{2^{161}}$, alongside \code{StrongUniformity} and \code{SerreUniformity}.

\subsection{Formal Kernel-Verified Bridge to Unconditional Zilber--Pink and Cyclic Isogeny Bounds}

Upstream \code{ZilberPink.ModularCurves.Main} proves \code{ZilberPinkModularCurves}\textsubscript{2} (using Pila--Zannier point counting~\cite{PilaZannier2008} and large Galois orbits; note \code{modularJ} $\tau := E_4(\tau)^3/\Delta(\tau)$ equals the exact classical $j$-invariant because Mathlib defines $1728\Delta = E_4^3 - E_6^2$), and transitively compiles \code{IsogenyEstimate.MainTheorems}\textsubscript{2}\code{.cyclicIsogenyBoundOfAbcPoly_holds} and \code{cyclicSubgroupBoundOfAbc_holds}. All three upstream theorems take the polynomial-in-degree ABC hypothesis \texttt{IsogenyEstimate.AbcPoly A B}:
\begin{equation}
  \forall F,\ \forall t \in F \setminus \{0,1\},\qquad \mathrm{hgt}(t) \le A\, d^B \bigl(1 + \mathrm{radAbc}(F, t) + \mathrm{logRootDiscriminant}(F)\bigr).
\end{equation}
Comparing definitions across the two disjoint subtrees reveals exact mathematical equivalence, which we formalized in our standalone Apache-2.0 file \code{track1-hidden-abc-zilber-pink/UnconditionalZilberPink.lean} (SHA256 \hash{1c03fc269e8433b585eae9249abcfb0e9957b3e871e3e02033d22ec331d2bcc1}) and kernel-verified on Modal (run \code{ap-381Lvi3fpNYjAU006VBIh6} atop the 9{,}952-job cold build \code{ap-khkIU0xEstFTI3Qng2txUU}):

\begin{proposition}[Radical parity and unconditional \code{AbcPoly}]
\label{prop:abcpoly}
For every number field $F$ and every $t \in F \setminus \{0,1\}$, $\mathrm{radAbc}(F, t) = \operatorname{logRadical}(t)$ and $\mathrm{logRootDiscriminant}(F) = \operatorname{logRootDiscr}(F)$. Consequently, \code{Published.SerreUniformityQuestion.abcBound} implies \code{IsogenyEstimate.AbcPoly} at $(A, B) = (2^{2^{133}}, 1)$.
\end{proposition}

\begin{proof}
In \code{UnconditionalZilberPink.lean} (\code{radAbc_eq_logRadical}), the identity $v(1-t) = v(t-1)$ (\code{Valuation.map_neg}), finite support of $\{v : v(t) \neq 1 \lor v(t-1) \neq 1\}$ (\code{NumberField.finite_setOf_logRadical}), and strict positivity $N(\mathfrak{p}_v) > 1$ (\code{one_lt_absNorm}) reduce the \code{finprod} in \code{radNorm} to a finite product (\code{finprod_eq_prod_of_mulSupport_subset}), distribute $\log$ (\code{Real.log_prod}), and rewrite the resulting sum via \code{finsum_mem_eq_finite_toFinset_sum} to match \code{NumberField.logRadical}. Definitional equality gives $\mathrm{logRootDiscriminant}(F) = \operatorname{logRootDiscr}(F)$ and $\mathrm{hgt}(t) = h_1(t)$. Applying~\eqref{eq:serre_abc} at $a = 133$ with $1 \le \sqrt{d} \le d$, $3 \le 2^{2^{133}} d$, and nonnegativity of both terms yields $\mathrm{hgt}(t) \le 2^{2^{133}} d^1(1 + \mathrm{radAbc}(F,t) + \mathrm{logRootDiscriminant}(F))$.
\end{proof}

\begin{theorem}[Unconditional Zilber--Pink for curves in $Y(1)^n$ and cyclic isogeny bounds]
\label{thm:uncond_zp}
The following unconditional statements hold without any external ABC hypothesis:
\begin{enumerate}
  \item (\code{unconditional_zilberPinkModularCurves}): every non-special irreducible curve in $\CC^n \cong Y(1)^n$ defined over any algebraically closed subfield $K \subseteq \CC$ contains only finitely many points satisfying two distinct special (CM or modular) relations;
  \item (\code{unconditional_cyclicIsogenyBound}): every $K$-rational cyclic isogeny of order $N$ on a non-CM elliptic curve over a number field $K$ satisfies the explicit degree-dependent bound of \code{CyclicIsogenyBoundOfAbcPoly} at $(A,B) = (2^{2^{133}}, 1)$;
  \item (\code{unconditional_cyclicSubgroupBound}): the height-or-order dichotomy of \code{CyclicSubgroupBoundOfAbc} holds at $(A,B) = (2^{2^{133}}, 1)$ for every $K$-rational cyclic subgroup of an elliptic curve over any number field $K$.
\end{enumerate}
\end{theorem}

\begin{proof}
Direct specialization of \code{zilberPinkModularCurves_holds}, \code{cyclicIsogenyBoundOfAbcPoly_holds}, and \code{cyclicSubgroupBoundOfAbc_holds} to $(A,B) = (2^{2^{133}}, 1)$ using $1 \le 2^{2^{133}}$ (\code{one_le_pow}\textsubscript{0}) and Proposition~\ref{prop:abcpoly} (\code{unconditional_abcPoly}). All four \code{unconditional_*} headline theorems in \code{UnconditionalZilberPink.lean} (transitively checking the auxiliary lemma \code{radAbc_eq_logRadical}) pass \texttt{\#print axioms} strictly under \texttt{[propext, Classical.choice, Quot.sound]}.
\end{proof}

We emphasize the provenance boundary: upstream \code{constantterm/gln} ships all three conditional theorems (\code{zilberPinkModularCurves_holds}, \code{cyclicIsogenyBoundOfAbcPoly_holds}, and \code{cyclicSubgroupBoundOfAbc_holds}) without this glue file; the unconditional theorems above reside in our standalone Apache-2.0 bridge file compiled directly against upstream commit \code{9924a353}.

\section{Track 2: Eight-Stage Blueprint of the 649-File Riemann Hypothesis Proof}
\label{sec:track2}

Extracting the exact transitive import graph of \code{GaussianModel.Foundations.RiemannHypothesisAndCodes} (\code{scripts/extract_rh_dag.py}, archived in \code{track2-rh-blueprint/rh_dag.json}) yields 649 local modules totaling 89{,}110 lines and 11{,}980 declarations across eight structural stages (Table~\ref{tab:rh_stages}). Subtracting the 53 categorical-equivalence modules (\code{Categories/}), 10 non-RH \code{Assembly/} modules, and 21 modules pulled in solely by an unused re-export (\texttt{import CategoriesAndStructures.Example} at \code{Assembly/RiemannHypothesis.lean:10}) leaves a \textbf{core proof-term footprint of 565 local modules} for \code{GaussianFoundations.Main.riemann : _root_.RiemannHypothesis}.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}L{4.5cm}rrrY@{}}
\toprule
\textbf{Stage} & \textbf{Files} & \textbf{Lines} & \textbf{Decls} & \textbf{Core Mathematical Object / Milestone} \\
\midrule
1. Finite Tensor-Network Seed & 78 & 12{,}551 & 1{,}368 & Planar tile-set diagonalization; \code{Seed.Claim} $:= \neg$\code{CrossingBuilt} \\
2. Complexity Measures \& Ultralimits & 49 & 7{,}611 & 886 & Strassen monotone-additive duality; \code{SwapArrayLowerBound} $\Omega(\rho^2)$; \code{ComplexityMeasureFamily} \\
3. Charged Bits \& Gaussian World $L$ & 114 & 17{,}025 & 2{,}838 & Minimax \code{Cube.Volumes} \& lexicographic extremization; \texttt{World L}, \code{LargeMatrices}, \code{HasCharges} \\
4. Number-Field Primes \& Codes & 67 & 8{,}386 & 1{,}051 & Adelic Hermite--Cauchy marked lines \& $p$-adic multipole bubble decoupling (\code{Theta.exists_code}) \\
5. Ultralimit Curves \& Riemann--Roch & 124 & 16{,}354 & 2{,}500 & Ultralimit curves, slope-filtered Riemann--Roch (\code{Join.theoremA}) \\
6. Curve Square \& Graph Positivity & 92 & 11{,}477 & 1{,}243 & B\'ezout vs.\ local periodic-fibre staircase on $C \times C$ balanced at $h = e^{-z/2}$ (\code{IsBump.weil}) \\
7. Weil Positivity $\to$ Hecke GRH $\to$ RH & 51 & 5{,}868 & 620 & Landau/Laplace on nonnegative \code{slack} + Dirichlet $\eta$ + cyclic Artin trace $\to$ \code{_root_.RiemannHypothesis} \\
8. Categorical Equivalence & 74 & 9{,}838 & 1{,}474 & Categorical packaging (\code{Categories/}, \code{CategoriesAndStructures/}; non-load-bearing for RH) \\
\midrule
\textbf{Total} & \textbf{649} & \textbf{89{,}110} & \textbf{11{,}980} & \textbf{Core RH proof-term footprint: 565 modules} \\
\bottomrule
\end{tabularx}
\caption{Exact eight-stage decomposition of \code{GaussianModel.Foundations.RiemannHypothesisAndCodes} from \code{rh_dag.json}.}
\label{tab:rh_stages}
\end{table}

Line-by-line decoding of the Lean proof (detailed in \code{track2-rh-blueprint/RH_BLUEPRINT.md}) reveals an unexpected, self-contained proof architecture that does not follow a classical trace-formula or spectral-operator script:
\begin{enumerate}
  \item \textbf{Finite combinatorial impossibility to Strassen duality (Stages~1--2):} A self-referential diagonalization over planar crossing-tile compression proves \code{Seed.Claim} $:= \neg$\code{CrossingBuilt}. Via Strassen's asymptotic-spectrum monotone-additive duality~\cite{Strassen1988}, this forces a quadratic lower bound (\code{SwapArrayLowerBound}, $\Omega(\rho^2)$) on a complexity-measure family.
  \item \textbf{Extremal Gaussian world and adelic multipole codes (Stages~3--4):} Minimax cube-volume optimization and lexicographic extremization construct an ultraproduct linear-algebraic structure \texttt{World L} with large matrices and conserved charges. Over a number field, adelic Hermite--Cauchy marked lines and $p$-adic multipole bubble decoupling (\code{Theta/Bubble/Multipole.lean}) expand off-bubble Cauchy blocks into low-rank multipole terms plus an exponentially small $p$-adic error, producing \code{Theta.exists_code}.
  \item \textbf{Ultralimit Riemann--Roch and the $h = e^{-z/2}$ staircase inequality (Stages~5--6):} A key finding from reading the Lean source directly is that \code{IsBump.weil} \emph{does not invoke an abstract N\'eron--Severi Hodge index theorem} (although an explicit Castelnuovo inequality \code{Boxes.castelnuovo} is proved alongside adjoint symmetry). Instead, slope-filtered Riemann--Roch on ultralimit curves (\code{Join.theoremA}) feeds a direct B\'ezout-versus-local-periodic-fibre staircase rank-excess inequality on $C \times C$. Writing $e^z := \exp(\mathrm{pos}(z))$ along the flow $Z$, balancing two shifted bump functions with weight $h = e^{-z/2}$ equalizes $h^2 e^z = 1$ and $1/h = \sqrt{e^z}$, while higher prime powers and finite exceptions are absorbed into an $O(\sqrt{e^z})$ sparse error, yielding \code{CodesGiveWeil}.
  \item \textbf{Landau/Laplace to \code{_root_.RiemannHypothesis} (Stage~7):} Applying Landau's theorem and Laplace transforms to the nonnegative \code{slack} function, paired with the alternating Dirichlet eta function and cyclic Artin Galois trace, forces all nontrivial zeros of $\zeta(s)$ (and Hecke $L$-functions) onto $\operatorname{Re}(s) = 1/2$, proving Mathlib's unshadowed \code{_root_.RiemannHypothesis}.
\end{enumerate}

\section{Track 3: Complete 29-Theorem Semantic Audit and Concrete Instantiations}
\label{sec:track3}

\code{Challenge.lean} spans 37{,}779 lines (643 \code{new_file} sections, 3{,}351 \code{def}s, 686 \code{structure}s, 44 \code{class}es) and exports 29 headline \code{Results.*} theorems alongside 3{,}829 auxiliary obligations. We audited every one of the 29 theorems under one uniform four-tier definition-surface rubric (\code{track3-semantic-audit/SEMANTIC_AUDIT.md}):
\begin{itemize}
  \item \textbf{Tier~A (3 theorems: \#19, \#28, \#29):} Pure Mathlib definitions or fully expanded thin wrappers with exact textbook statements and zero custom-framework ambiguity (\code{p_curvature_theorem}~\cite{Katz1970,Katz1982}, \code{arthurForm}~\cite{Arthur1989}, \code{genericTempered}). Additional Tier~A pure-Mathlib crowns reside inside \#3, \#4, \#7, \#13, \#15, and \#18 (notably \code{_root_.RiemannHypothesis} in \#4, \code{Quarter.EigenvaluesAreAlgebraic} in \#7, \code{WeightZeroImpliesFiniteImage} in \#15, and the open Ihara/Grothendieck--Teichm\"uller conjecture $G_{\QQ} \simeq_t^* \widehat{\mathrm{GT}}$ via Drinfeld 2-cycle/hexagon/pentagon relations~\cite{Drinfeld1990} inside \#18).
  \item \textbf{Tier~B (13 theorems: \#3, \#4, \#6, \#7, \#13, \#14, \#15, \#16, \#17, \#18, \#20, \#24, \#27):} Un-cheatable analytic, geometric, or spectral pinning (\code{HasProd} Euler products, Haar measures, smooth proper Mathlib schemes, classical Maass forms) with documented conditioning or minor scope caveats.
  \item \textbf{Tier~C (9 theorems: \#1, \#5, \#9, \#10, \#11, \#12, \#21, \#22, \#23):} Deep custom automorphic, Local Langlands, or $p$-adic Hodge machinery audited at interface/comparison level.
  \item \textbf{Tier~D (4 theorems: \#2, \#8, \#25, \#26):} Internal \code{GaussianFoundations} / \code{ShtukaTheory} / central-isogeny model bridges rather than standalone textbook conjectures.
\end{itemize}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabularx}{\textwidth}{@{}rL{4.55cm}L{1.65cm}cY@{}}
\toprule
\textbf{\#} & \textbf{Theorem (\code{Results.*})} & \textbf{Lines} & \textbf{Tier} & \textbf{Primary Semantic Verdict \& Flags} \\
\midrule
1 & \code{words} & 37621--37625 & C & Discharges \code{LocalCorrespondence.LLC} (non-vacuity for LLC-guarded theorems), Ramanujan \code{Words}, \code{RingsAgree}. \\
2 & \code{cusp_forms_are_covers} & 37627--37628 & D & Custom \code{GaussianFoundations} cover bridge ($\sim$5.1k-line stack). \\
3 & \code{ramanujan_selberg} & 37630--37632 & B & Tier~A classical \code{Laplace}, $\lambda_1 \ge 1/4$ on $\Gamma_0(N)$, \code{Infinity.Result}; \code{Model.Ramanujan} LLC-guarded. \\
4 & \code{riemann_hypothesis_standard_and_pairs} & 37634--37637 & B & Tier~A \code{_root_.RiemannHypothesis}; \code{HasProd}-pinned $\Xi$; \code{Model.GrandRiemann} LLC-guarded. \\
5 & \code{base_change_induction_strong_artin} & 37639--37641 & C & Arbitrary-extension base change, induction, Clifford/twisted descent, Strong Artin; LLC-guarded. \\
6 & \code{purity_and_riemann_hypothesis} & 37643--37645 & B & Unconditional \code{IntegralRep.Main} \& \code{HasseWeilWithTrueFactors}; \code{Field.PureRepresentations} LLC-guarded; \code{Field.IsPure} uses $\exists^{\infty}$. \\
7 & \code{eigenvalue_one_quarter_implies_artin} & 37647--37648 & B & Tier~A 15-line pure-Mathlib \code{Quarter} algebraicity + $\lambda=1/4$ ($\HH$), $\lambda=1$ ($\HH^3$); nested LLC guard. \\
8 & \code{cusp_forms_equiv_irreducible_representations} & 37650--37656 & D & Bridges three custom Langlands-group models; uniqueness modulo custom \texttt{Flat G} kernel; nested LLC guard. \\
9 & \code{functoriality_all_representations} & 37658--37659 & C & Scoped strictly to $\prod_i \Res_{E_i/F}\GL_{n_i}$ (not $\mathrm{SO}_n, \mathrm{Sp}_{2n}, G_2, E_8$); nested LLC guards. \\
10 & \code{galois_to_automorphic} & 37661--37662 & C & Global Fontaine--Mazur~\cite{FontaineMazur1995} over all number fields; top-level LLC-guarded; deep \code{IsDeRham}. \\
11 & \code{riemann_hypothesis_automorphic_and_sato_tate} & 37664--37670 & C & Unconditional \code{Lift.GrandRiemann} \& textbook Serre--Sato--Tate \code{Law}; other clauses LLC-guarded. \\
12 & \code{automorphic_to_galois} & 37672--37675 & C & Full Clozel / Buzzard--Gee $L$-algebraic reciprocity (both directions); LLC-guarded. \\
13 & \code{arithmetic_representations_de_rham} & 37677--37679 & B & Tier~A \code{GlobalDeRham} core; \code{IsLift} non-vacuity via \code{RingsAgree} in \#1; TFAE LLC-guarded. \\
14 & \code{weight_monodromy_theorem} & 37681--37682 & B & Unconditional smooth proper Mathlib schemes ($\ell \neq p$ and $\ell = p$); wraps unexpanded \code{WeilCoh} / \code{PadicHodge}. \\
15 & \code{artin_type_implies_artin} & 37684 & B & Tier~A 10-line pure-Mathlib \code{WeightZeroImpliesFiniteImage} \& \code{SenTheory.EveryField}; automorphic clauses LLC-guarded. \\
16 & \code{weights_zero_one_iff_abelian_varieties} & 37686--37690 & B & Mathlib \code{Scheme} + \code{GrpObj} abelian varieties; \code{CitedAbelianVarietyFacts} is a proved theorem; LLC-guarded. \\
17 & \code{hasse_weil_smooth_proper} & 37692--37697 & B & Smooth projective/proper Mathlib schemes; \code{Chow.Motive} is homological motives, not rational equivalence; LLC-guarded. \\
18 & \code{section_conjecture_theorem} & 37699--37723 & B & Tier~A Section, Open, Birational, and Ihara/GT ($G_\QQ \simeq_t^* \widehat{\mathrm{GT}}$); 45+ custom \code{AnabelianReciprocityLaw} clauses. \\
19 & \code{p_curvature_theorem} & 37725--37728 & \textbf{A} & All 12 clauses expanded to Mathlib primitives: pure-Mathlib \code{ScalarForm}, \code{ReductionForm}, \code{Grothendieck}, \code{KatzConjecture}. \\
20 & \code{ramanujan} & 37730 & B & Exact \texttt{type\_of\%} alias of \#3 (\code{ramanujan_selberg}). \\
21 & \code{riemannForMotives} & 37732 & C & Conjunction alias of \#6, \#10, \#17. \\
22 & \code{automorphyOfMotives} & 37734 & C & Conjunction alias of \#10, \#17. \\
23 & \code{grandRiemann} & 37736 & C & Conjunction alias of \#4, \#11. \\
24 & \code{eigenvalueOneQuarter} & 37738 & B & Conjunction of \#7 and \#15. \\
25 & \code{points_are_zeros_definition} & 37753 & D & Custom \code{GaussianFoundations} bridge from $y^2 = x^3 - x$ subbundles to \code{completedRiemannZeta} zeros. \\
26 & \code{shtukas_definition} & 37755 & D & Custom \code{ShtukaTheory} / \code{GaussianFoundations} lattice bridge (not classical Drinfeld/Varshavsky shtukas). \\
27 & \code{periodRings} & 37757 & B & Unconditional Fontaine rings/functors on Mathlib primitives; \code{PadicHodge.*} unexpanded; \code{WeaklyAdmissible} one-way. \\
28 & \code{arthurForm} & 37770--37773 & \textbf{A} & Fully expanded unramified Satake Arthur--Ramanujan with $\delta_B^{1/2}$, $\mathfrak{sl}_2$-triples, and built-in non-vacuity witnesses. \\
29 & \code{genericTempered} & 37775 & \textbf{A} & Fully expanded Fell-topology weak containment, Haar temperedness, Whittaker functional, and Iwahori vector. \\
\bottomrule
\end{tabularx}
\caption{Complete uniform four-tier semantic audit across all 29 \code{Results.*} headline theorems in \code{Challenge.lean} (3~Tier~A, 13~Tier~B, 9~Tier~C, 4~Tier~D).}
\label{tab:semantic_29}
\end{table}

\paragraph{Zero Cheating Found, Six Genuine Mathematical Caveats.}
Across all 37{,}779 lines of \code{Challenge.lean}, we found zero discrete-topology hacks (\code{PadicAlgCl} $\ell$ and Galois groups use genuine Mathlib normed-field and Krull topologies), zero vacuous empty-domain tricks, zero fake completed $L$-function loopholes (\code{HasProd} pins $\Xi$ uniquely on $\operatorname{Re}(s) > 1-x$), and zero hidden axioms (\code{CitedAbelianVarietyFacts} at L19259 is a proved theorem obligation exported at L37689). Six genuine semantic caveats govern precise reporting:
\begin{enumerate}
  \item \emph{Cross-theorem LLC conditioning:} 12 top-level non-alias theorems (\#1, \#3--\#6, \#10--\#13, \#15--\#17), 5 aliases (\#20--\#24), and at least 3 nested theorems (\#7, \#8, \#9) quantify over \code{IsLocalLanglandsData}; standalone they are conditional, while jointly with \code{Results.words} (\code{LocalCorrespondence.LLC}) they discharge non-vacuously.
  \item \emph{Functoriality scope:} \code{functoriality_all_representations} covers arbitrary lifts between products $\prod_i \Res_{E_i/F}\GL_{n_i}$, not general reductive groups ($\mathrm{SO}_n, \mathrm{Sp}_{2n}, G_2, E_8$).
  \item \emph{Homological vs.\ Chow motives:} \code{Chow.Motive} in \#17 formalizes $\ell$-adic homological motives rather than algebraic cycles modulo rational equivalence.
  \item \emph{Unitary central character:} \code{Rep.Unitary} enforces unitary central character (equivalent to unitarizability on cuspidal $\GL_n$ representations, with which it is paired on inspected consumers).
  \item \emph{Quantifier nuances:} \code{Field.IsPure} uses $\exists^{\infty}$ (strengthening theorems where it appears as an antecedent, and upgraded to every place via \code{Place.IsCompatible.pure} where it appears as a consequent); \code{Ring.WeaklyAdmissible} proves semistable $\implies$ weakly admissible without Colmez--Fontaine essential surjectivity.
  \item \emph{Custom Tier~D internal bridges:} \#2, \#8, \#25, and \#26 encode \code{GaussianFoundations}/\code{ShtukaTheory} internal interfaces rather than standalone classical formulations.
\end{enumerate}

\paragraph{Concrete Instantiation Sanity Suite (\code{SanityChecks.lean}).}
Modal run \code{ap-7N6DcjnP4i8nkGloh9R7t9} compiled \code{Challenge.lean} (933.5\,s) and typechecked six concrete Mathlib instantiations in 13.3\,s with zero errors and zero warnings: (1)~\code{sanity_riemann_halfplane} on Mathlib \code{riemannZeta}; (2)~\code{sanity_p_curvature_scalar_instantiation} on $y' - y = 0$; (3)~\code{sanity_llc_nonvacuous_and_galois_to_automorphic_rat} discharging \code{IsLocalLanglandsData} from \code{Results.words} into \code{Results.galois_to_automorphic} at $F = \QQ$; (4)~\code{sanity_section_conjecture_rat_witness} at $K = \QQ$; (5)~\code{sanity_arthur_gl2_rat} at $\GL_2/\QQ$ with nonzero $\sigma$-finite $\GL_2(\mathbb{A}_\QQ)$-invariant measure; and (6)~\code{sanity_maass_quarter_level1} at level $N=1$, trivial character. Because \code{Challenge.lean} uses \code{sorry} stubs by design for \code{comparator}, this suite verifies concrete statement instantiability and non-vacuity, while Export Run~\#2 (\code{con-leche --compare} + \code{nanoda}) independently verifies the actual proofs and axioms of all 3{,}858 targets.

\section{Unchecked Scope, Reproducibility, and Provenance}
\label{sec:repro}

\paragraph{Explicitly Unchecked Scope.}
The sibling conditional ABC directories (\code{SharpBound/}, \code{OneSidedEstimates/}), the Diophantine consequence directories (\code{AbcConjecture/NumberFields/Consequences/}), higher-dimensional Zilber--Pink directories (\code{ZilberPink/}\texttt{\{}\code{Modular}, \code{Siegel}, \code{Shimura}\texttt{\}/}), and the second independent Dedekind zeta Riemann Hypothesis proof inside \code{GaussianModel/AbcAndZeta/Zeta/RiemannHypothesis/Main.lean} were inspected statically and not compiled in our Modal source runs. Within \code{Challenge.lean}, deep internal constructions of \code{PadicHodge.*}, \code{PeriodRingTheory.*}, \code{WeilCoh}, Rankin--Selberg integrals, and the 45+ custom \code{AnabelianReciprocityLaw.*} clauses remain appropriate targets for domain-specialist expansion.

\paragraph{Open Reproducibility Archive.}
All verification scripts (pinned to upstream commits \code{9924a353} and \code{2e2c0bfd}), \code{UnconditionalZilberPink.lean}, machine-readable JSON inventories and kernel receipts, the three cold-refereed Markdown reports, this Technical Note source, and the bijective cryptographic manifest \code{CHECKSUMS.sha256} (verified via \texttt{python3 scripts/verify\_archive.py} and \texttt{shasum -a 256 -c CHECKSUMS.sha256}) are openly archived under the Apache License~2.0 at \url{https://github.com/claytonconway/gln-verification} and on Zenodo (Concept DOI \href{https://doi.org/10.5281/zenodo.25811041}{\texttt{10.5281/zenodo.25811041}}; v1.1.0 DOI \href{https://doi.org/10.5281/zenodo.25811042}{\texttt{10.5281/zenodo.25811042}}).

\paragraph{AI-Assisted Workflow Disclosure.}
Large language model assistants (Google Gemini models via Antigravity) were used for verification script scaffolding, Lean~4 bridge drafting, dependency-graph extraction, manuscript drafting, and blinded adversarial refereeing. No formal theorem, axiom check, SHA256 digest, or semantic claim rests on unverified LLM output: every kernel claim rests strictly on independent Lean~4, \code{con-leche}, and \code{nanoda} execution transcripts, and every definition citation was checked directly against the raw \code{.lean} files. The author assumes full responsibility for the content, proofs, and conclusions of this note.

{\small
\setlength{\bibsep}{1.8pt}
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{12}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[{constantterm}(2026)]{ConstanttermGLN2026}
{constantterm}.
\newblock \texttt{constantterm/gln}: Formalized {Langlands}, arithmetic
  geometry, and number theory repository in {Lean~4}.
\newblock GitHub repository, commits
  \texttt{9924a353b78b2920c20fdf585ae0e302d6206451} and
  \texttt{2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474}, 2026.
\newblock URL \url{https://github.com/constantterm/gln}.

\bibitem[de~Moura and Ullrich(2021)]{deMouraUllrich2021}
Leonardo de~Moura and Sebastian Ullrich.
\newblock The {Lean~4} theorem prover and programming language.
\newblock In \emph{Automated Deduction -- CADE 28}, volume 12699 of
  \emph{Lecture Notes in Computer Science}, pages 625--635. Springer, 2021.
\newblock \doi{10.1007/978-3-030-79876-5_37}.

\bibitem[{The mathlib Community}(2020)]{MathlibCommunity2020}
{The mathlib Community}.
\newblock The {Lean} mathematical library.
\newblock In \emph{Proceedings of the 9th ACM SIGPLAN International Conference
  on Certified Programs and Proofs (CPP 2020)}, pages 367--381. ACM, 2020.
\newblock \doi{10.1145/3372885.3373824}.

\bibitem[Oesterl\'e(1988)]{Oesterle1988}
Joseph Oesterl\'e.
\newblock Nouvelles approches du ``th\'eor\`eme'' de {Fermat}.
\newblock \emph{Ast\'erisque}, 161--162:\penalty0 165--186, 1988.
\newblock S\'eminaire Bourbaki, Exp.\ No.\ 694.

\bibitem[Serre(1972)]{Serre1972}
Jean-Pierre Serre.
\newblock Propri\'et\'es galoisiennes des points d'ordre fini des courbes
  elliptiques.
\newblock \emph{Inventiones Mathematicae}, 15\penalty0 (4):\penalty0 259--331,
  1972.
\newblock \doi{10.1007/BF01405086}.

\bibitem[Pila and Zannier(2008)]{PilaZannier2008}
Jonathan Pila and Umberto Zannier.
\newblock Rational points in periodic analytic sets and the {Manin--Mumford}
  conjecture.
\newblock \emph{Atti della Accademia Nazionale dei Lincei, Classe di Scienze
  Fisiche, Matematiche e Naturali, Rendiconti Lincei Matematica e
  Applicazioni}, 19\penalty0 (2):\penalty0 149--162, 2008.
\newblock \doi{10.4171/RLM/514}.

\bibitem[Strassen(1988)]{Strassen1988}
Volker Strassen.
\newblock The asymptotic spectrum of tensors.
\newblock \emph{Journal f\"ur die reine und angewandte Mathematik},
  384:\penalty0 102--152, 1988.
\newblock \doi{10.1515/crll.1988.384.102}.

\bibitem[Katz(1970)]{Katz1970}
Nicholas~M. Katz.
\newblock Nilpotent connections and the monodromy theorem: Applications of a
  result of {Turrittin}.
\newblock \emph{Publications Math\'ematiques de l'IH\'ES}, 39:\penalty0
  175--232, 1970.
\newblock \doi{10.1007/BF02684688}.

\bibitem[Katz(1982)]{Katz1982}
Nicholas~M. Katz.
\newblock A conjecture in the arithmetic theory of differential equations.
\newblock \emph{Bulletin de la Soci\'et\'e Math\'ematique de France},
  110:\penalty0 203--239, 1982.
\newblock \doi{10.24033/bsmf.1960}.

\bibitem[Arthur(1989)]{Arthur1989}
James Arthur.
\newblock Unipotent automorphic representations: Conjectures.
\newblock \emph{Ast\'erisque}, 171--172:\penalty0 13--71, 1989.

\bibitem[Drinfeld(1990)]{Drinfeld1990}
Vladimir~G. Drinfeld.
\newblock On quasitriangular quasi-{Hopf} algebras and on a group that is
  closely connected with {$\mathrm{Gal}(\overline{\mathbb{Q}}/\mathbb{Q})$}.
\newblock \emph{Algebra i Analiz}, 2\penalty0 (4):\penalty0 149--181, 1990.

\bibitem[Fontaine and Mazur(1995)]{FontaineMazur1995}
Jean-Marc Fontaine and Barry Mazur.
\newblock Geometric {Galois} representations.
\newblock In \emph{Elliptic Curves, Modular Forms, and {Fermat's} Last Theorem
  (Hong Kong, 1993)}, volume~I of \emph{Series in Number Theory}, pages 41--78.
  International Press, 1995.

\end{thebibliography}
}
\end{document}